\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Cx}{\mathbb C}

\newcommand{\tp}{^{\mathsf T}}
\newcommand{\HS}[1]{\|#1\|_2^2}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}

\title{The Worst Case of the Cyclic Kaczmarz Method\\ and of Cyclic Coordinate Descent}
\hypersetup{pdftitle={The Worst Case of the Cyclic Kaczmarz Method and of Cyclic Coordinate Descent},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The cyclic Kaczmarz method solves a consistent linear system with $T$ equations by projecting onto the solutions of one equation after the other, again and again in the same order. The same process describes a linear model that learns $T$ tasks with one data point each. Let the rows have length $1$, let the start have distance $1$ to a solution, and let the forgetting $F$ be the average squared residual of the $T$ equations after $m$ cycles. For $T\ge2$, and $n\ge2$ below, we determine the order of the worst case, with constants that are independent of all parameters:
\begin{itemize}[leftmargin=1.5em]
\item In dimension $d\ge2$ the worst case of $F$ has order $\min(1,\,T\min(\sqrt T,d-1)/m)$. In every dimension $F\le432\,T^{3/2}/m$. The previous best bounds are of order $T\min(T,d)/m$ from above and, for $m\ge T$, of order $T/m$ from below.
\item If every task has $r$ orthonormal data points and a solution space of dimension $q\ge1$, the worst case has order $\min(1,\,T\min(\sqrt{rT},T,q)/m)$.
\item For a convex quadratic function of $n$ variables, $k$ cycles of exact cyclic coordinate descent leave an error of at most $216\,n^{5/2}R^2/k$, where $R^2$ is the squared distance of the start to a minimizer, with each coordinate weighted by the second derivative in it. The worst case has order $\min(n,\,n^{5/2}/k)\,R^2$.
\end{itemize}
The proof of the upper bound uses a trace identity for the lower triangular part of the matrix of inner products of the rows.
\end{abstract}

\section{Introduction}

Let $x_1,\dots,x_T\in\R^d$ be unit vectors and let the equations $\ip{x_j}w=y_j$ have a common solution $w^*$. The Kaczmarz method goes through the equations in a fixed order and projects the current point orthogonally onto the solutions of one equation at a time. One pass is a cycle. The method also describes a linear model that is trained to convergence on $T$ tasks with one data point each, one task after the other, in the same order again and again. After $m$ cycles the model has partly forgotten the earlier tasks. The \emph{forgetting}
\[
F=\frac1T\sum_{j=1}^T\bigl(\ip{x_j}{w_{mT}}-y_j\bigr)^2
\]
is the average squared error over the tasks for the point $w_{mT}$ after $m$ cycles. How large can $F$ be, if the start has distance $1$ to $w^*$?

For tasks with any number of data points the worst case has order $\min(1,T^2/m)$~\cite{S,Zh}. For one data point per task, bounds of order $T\min(T,d)/m$ from above~\cite{S,Ev} and of order $T/m$ from below, for $m\ge T$ and already in dimension $2$~\cite{Ev}, were known. In~\cite{Zh} it is pointed out that the case of one data point per task is separate. We determine the order of the worst case in this setting, for every common number of data points, and for exact cyclic coordinate descent on convex quadratic functions.

Throughout, a task is given by a matrix $X_j$ with $r_j$ orthonormal rows in $\R^d$, and $P_j=I-X_j\tp X_j$ is the projection onto the solutions of the homogeneous task. For one data point, $r_j=1$ and $X_j=x_j\tp$. Put $\tau=r_1+\dots+r_T$. We may assume $w^*=0$, so one cycle is the matrix $M=P_T\cdots P_1$, and
\[
F=\frac1T\sum_{j=1}^T|X_jM^mw_0|^2,\qquad|w_0|=1 .
\]
If the rows of $X_j$ are not orthonormal but $X_j$ has operator norm at most $1$, then $F$ is at most the forgetting for the projections, so the upper bounds stay true.

\begin{theorem}\label{up}
For all $T,d,r_j,m\ge1$,
\[
F\le\frac{432\,(T-1)\sqrt\tau}{m+1} .
\]
For one data point per task, $F\le432\,T^{3/2}/m$ in every dimension.
\end{theorem}

\begin{theorem}\label{low}
Let $T\ge2$, $r,q,m\ge1$ and $Q=\min(\sqrt{rT},T,q)$. There are $T$ tasks with $r$ orthonormal rows each in $\R^{r+q}$, and a start $w_0$ with $|w_0|=1$, such that
\[
F\ge\min\Bigl(\frac1{2300},\ \frac{TQ}{3.3\cdot10^6\,m}\Bigr).
\]
\end{theorem}

In the following corollaries $\Theta$ hides absolute constants.

\begin{corollary}[one data point per task]\label{one}
For all $T\ge2$, $d\ge2$ and $m\ge1$ the supremum of $F$ over all unit vectors $x_1,\dots,x_T\in\R^d$ and all starts is $\Theta(\min(1,T\min(\sqrt T,d-1)/m))$. The supremum over all dimensions is $\Theta(\min(1,T^{3/2}/m))$.
\end{corollary}

\begin{corollary}[common rank]\label{rk}
Let $T\ge2$, and let all tasks have rank $r\ge1$ in $\R^d$ with $q=d-r\ge1$. The supremum of $F$ is $\Theta(\min(1,T\min(\sqrt{rT},T,q)/m))$ for all $m\ge1$.
\end{corollary}

So the order $T^2/m$ needs tasks with at least of order $T$ data points and solution spaces of dimension at least of order $T$.

\begin{corollary}[residual of the Kaczmarz method]\label{res}
Let $X$ have $T\ge2$ rows of length $1$. The supremum of $|X(w_{mT}-w^*)|^2=TF$ over all dimensions, rows and starts with $|w_0-w^*|=1$ is $\Theta(\min(T,T^{5/2}/m))$ for all $m\ge1$.
\end{corollary}

For coordinate descent let
\[
f(y)=\tfrac12y\tp Hy-c\tp y+\mathrm{const}\quad\text{on }\R^n,
\]
with $H$ positive semidefinite and $l_j=H_{jj}>0$, and assume that $f$ has a minimizer $y^*$. One cycle minimizes $f$ exactly over $y_1$, then over $y_2$, and so on up to $y_n$. Let $|y|_l^2=\sum_jl_jy_j^2$, and let $y^k$ be the point after $k$ cycles.

\begin{theorem}\label{cd}
After $k\ge1$ cycles, $f(y^k)-f(y^*)\le216\,n^{5/2}\,|y^0-y^*|_l^2/k$. For all $n\ge2$ and $k\ge1$, the supremum of $(f(y^k)-f(y^*))/|y^0-y^*|_l^2$ over all such $f$ and all $y^0\ne y^*$ is $\Theta(\min(n,n^{5/2}/k))$.
\end{theorem}

\paragraph{Idea of the upper bound.} Let $D=I-M$. The identity $D=E'^{\mathsf T}LE$ connects three quantities: $E$ and $E'$ measure the squared length that is lost in one cycle, forwards and backwards in the order, and $L$ is the lower triangular part of the matrix of inner products of the rows. The matrix $(I+zL)^{-1}$ is triangular with known diagonal, so its trace is known. This gives a subspace of small codimension on which $L$ is small. Call a direction fast if $M$ moves it quickly. After about $m$ cycles at most of order $\tau/\Lambda$ directions can still move faster than $\Lambda/m$ per cycle. Each of these fast directions loses at most of order $1/m$ per cycle, and the slow part loses at most of order $\Lambda/m$. The choice $\Lambda=\sqrt\tau$ balances the two and gives a loss of order $\sqrt\tau/m$ per cycle.

\paragraph{Idea of the lower bound.} In dimension at least of order $\sqrt T$, about $\sqrt T$ planes turn slowly with different frequencies. Each of them needs about $\sqrt T$ rows for its rotation, which uses up the $T$ rows. They come into phase after $m$ cycles, and then the state meets a group of rows that see a large error.

\paragraph{Related work.} The upper bound $T^2/m$ for every order and rank is from~\cite{S}. The bound $T(d-1)/(2m)$ for one data point per task and the lower bound $T/m$ are from~\cite{Ev}. The order $\min(1,T\min(T,q)/m)$ without a restriction on the number of data points, with $q$ the smallest dimension of a solution space, is from~\cite{Zh}; Corollary~\ref{rk} agrees with it for $r\ge T$. Bounds for the cyclic Kaczmarz method that depend on the rank, the correlations of the rows and the singular values of the matrix are in~\cite{YD}.

For cyclic coordinate descent on quadratic functions, bounds in terms of $n$, $k$ and the starting distance were known of order $n^3/k$ from above (implied by~\cite{S} and the duality of Section~\ref{sec:cd}) and of order $n^2/k$ from below for large $k$ (implied by~\cite{SY}). In~\cite{SH} the error is bounded by a constant times $\log^2(2n)\,(\Lambda_H^2/l_{\min}+l_{\max})\,R_0^2/k$ and by a constant times $n^2\,l_{\max}\,R_0^2/k$. Here $\Lambda_H$ is the largest eigenvalue of $H$, and $R_0$ is the largest distance between a point of the level set of the start and a minimizer. Theorem~\ref{cd} uses the distance at the start, which is at most $R_0$, and $R_0$ is infinite if $H$ is singular. Theorem~\ref{cd} and these two bounds do not imply each other. The lower bound for exact cyclic coordinate descent on quadratic functions is named as an open question in Section~3.1 of the arXiv version of~\cite{SH}. Theorem~\ref{cd} answers it for single variables in terms of $n$, $k$ and the starting distance, and not in terms of $\Lambda_H$, $l_{\min}$ and $R_0$. For a given condition number the rate is determined up to constant factors in~\cite{SY} when all $l_j$ are equal, and the exact asymptotic factor per cycle is in~\cite{Er}. Numerical bounds from semidefinite programs, for given numbers of blocks and cycles, are in~\cite{KG,AK}. Random orders are studied in~\cite{Fu} (one order, drawn once and reused) and~\cite{LS} (a new order in every cycle). Iterated orthogonal projections are also the subject of the thesis~\cite{Ko}. To our knowledge the bounds of this paper are new.

\paragraph{Scope.} The results give the order of the worst case. The constants in the upper and the lower bound differ by a factor of order $10^9$. The rows of the lower bound depend on $m$; for a fixed system the error decays exponentially in the number of cycles. For $r\ge T\ge3$ the bound of order $T^2/m$ in Corollary~\ref{rk} is quoted from~\cite{S}. The order of the equations is fixed, and coordinate descent is treated with exact steps on quadratic functions.

\section{Identities}

We write $|v|$ for the length of a vector and $\HS X=\tr(X\tp X)$ for the squared Hilbert-Schmidt norm of a matrix. A matrix $X$ is a \emph{contraction} if $|Xv|\le|v|$ for all $v$. Then $X\tp$ is one, and $\HS{XY}\le\HS Y$ and $\HS{YX}\le\HS Y$.

Stack the $X_j$ to a $\tau\times d$ matrix $A$ and consider $AA\tp$. Its diagonal blocks are identities, so its diagonal entries are $1$. Let $L$ be the lower triangular part of $AA\tp$ including the diagonal. Then $L$ has diagonal entries $1$ and
\begin{equation}\label{sym}
L+L\tp=I+AA\tp .
\end{equation}
Put $E=L^{-1}A$, $E'=L^{-\mathsf T}A$ and $D=I-M$.

\begin{lemma}\label{ids}
$M=I-A\tp E$ and $M\tp=I-A\tp E'$. Further, $E\tp E=I-M\tp M$, $E'^{\mathsf T}E'=I-MM\tp$ and $D=E'^{\mathsf T}LE$. In particular $M$ and $M\tp$ are contractions.
\end{lemma}

\begin{proof}
For $w\in\R^d$ let $y_0=w$, $y_j=P_jy_{j-1}$ and $e_j=X_jy_{j-1}$. Then $y_j=w-\sum_{i\le j}X_i\tp e_i$, so $X_jw=e_j+\sum_{i<j}X_jX_i\tp e_i$. For the stacked vector $e$ this says $Aw=Le$, so $e=Ew$ and $Mw=y_T=w-A\tp Ew$. Transposition gives $M\tp=I-A\tp L^{-\mathsf T}A=I-A\tp E'$. With $A=LE$ and~\eqref{sym},
\[
I-M\tp M=A\tp E+E\tp A-E\tp AA\tp E=E\tp(L\tp+L-AA\tp)E=E\tp E .
\]
The same computation with $L\tp$ in place of $L$ gives $E'^{\mathsf T}E'=I-MM\tp$. Finally $E'^{\mathsf T}LE=A\tp L^{-1}LL^{-1}A=A\tp E=D$.
\end{proof}

Let $\Delta_m=\sup_{|w|=1}|EM^mw|^2=\sup_{|w|=1}(|M^mw|^2-|M^{m+1}w|^2)$ be the largest loss of squared length in the cycle after $m$ cycles. The following is known from~\cite{Ev}.

\begin{lemma}\label{known}
For $m\ge1$, $F\le(T-1)\Delta_m/2$ and $\Delta_m\le q/m$, where $q$ is the smallest dimension of the kernel of some $X_j$. So $F\le(T-1)q/(2m)$.
\end{lemma}

\begin{proof}
Let $y=y_0=M^mw_0$ and $y_j=P_jy_{j-1}$. Since $X_jy_j=0$, $|X_jy|^2\le|y-y_j|^2\le j\sum_{i\le j}|y_{i-1}-y_i|^2\le j\Delta_m$, and $X_Ty=0$. So $F\le\frac1T\sum_{j<T}j\,\Delta_m=(T-1)\Delta_m/2$. Let $s_i=\HS{EM^i}$. It is nonincreasing in $i$, since $M$ is a contraction, and $s_1+\dots+s_m=\HS M-\HS{M^{m+1}}\le\rank M\le q$ by Lemma~\ref{ids}. So $\Delta_m\le s_m\le q/m$.
\end{proof}

\section{A trace identity and a key bound}

\begin{lemma}\label{trace}
For $z>0$ let $S=(I+zL)^{-1}$. Then $(2+z)\HS S+z\HS{A\tp S}=2\tau/(1+z)$ and $\HS{I-S}\le z\tau/2$.
\end{lemma}

\begin{proof}
$S$ is lower triangular with diagonal entries $1/(1+z)$, so $\tr S=\tau/(1+z)$. By~\eqref{sym},
\[
S\tp+S=S\tp\bigl[(I+zL)+(I+zL)\tp\bigr]S=S\tp\bigl[(2+z)I+zAA\tp\bigr]S .
\]
The trace gives the identity. It implies $\HS S\le2\tau/((1+z)(2+z))$, so
\[
\HS{I-S}=\tau-2\tr S+\HS S\le\tau-\frac{2\tau}{1+z}+\frac{2\tau}{(1+z)(2+z)}=\frac{z\tau}{2+z}\le\frac{z\tau}2 .\qedhere
\]
\end{proof}

\begin{lemma}\label{slow}
Let $Y$ be a $\tau\times d$ matrix and $z>0$. There is an orthogonal projection $\Pi$ on $\R^d$ with $\tr(I-\Pi)\le2z\tau$ and $z^2\HS{LY\Pi}\le\HS Y$.
\end{lemma}

\begin{proof}
Let $N=I-S=zLS$ with $S$ from Lemma~\ref{trace}. The matrix $N\tp N$ has at most $4\HS N\le2z\tau$ eigenvalues above $1/4$. Let $c_i$, $i\in\mathcal I$, be orthonormal eigenvectors for them. If $w$ is orthogonal to all $c_i$, then $|Nw|\le|w|/2$. Let $\Pi$ be the orthogonal projection onto $\{y:\ip{c_i}{(I+zL)Yy}=0\text{ for }i\in\mathcal I\}$, so $\tr(I-\Pi)\le|\mathcal I|\le2z\tau$. For $y$ in this space put $v=Yy$ and $w=(I+zL)v$. Then $v=Sw=w-Nw$ and $zLv=Nw$, so
\[
|zLv|\le|w|/2\le|w|-|Nw|\le|v| .
\]
Applied to the columns of $\Pi$ this gives $z^2\HS{LY\Pi}\le\HS{Y\Pi}\le\HS Y$.
\end{proof}

\begin{lemma}\label{key}
Let $l,z>0$, let $K$ and $W=\frac1lKX\tp LY$ be contractions on $\R^d$, with $\tau\times d$ matrices $X$ and $Y$. Then
\[
\HS W\le2z\tau+\frac{\|X\|_2\|Y\|_2}{lz} .
\]
\end{lemma}

\begin{proof}
Take $\Pi$ from Lemma~\ref{slow}. Then $\HS W=\HS{W\Pi}+\HS{W(I-\Pi)}$, and the second term is at most $\HS{I-\Pi}=\tr(I-\Pi)\le2z\tau$. The first one is, by the Cauchy-Schwarz inequality,
\[
\tr\bigl((W\Pi)\tp W\Pi\bigr)=\frac1l\tr\bigl((XK\tp W\Pi)\tp\,LY\Pi\bigr)\le\frac1l\|XK\tp W\Pi\|_2\,\|LY\Pi\|_2\le\frac1l\|X\|_2\cdot\frac1z\|Y\|_2 .\qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{up}}

\paragraph{Resolvents.} Since $M$ is a contraction, $\ip v{Dv}\ge0$ for all $v$. So for $l>0$
\[
|(D+l)v|^2\ge|Dv|^2+l^2|v|^2 .
\]
Hence $D+l$ is invertible, and $J_l=D(D+l)^{-1}$ and $G_l=l(D+l)^{-1}=I-J_l$ are contractions. All these matrices are functions of $M$ and commute. For $a,l>0$,
\begin{equation}\label{JG}
J_lG_a=aD(D+l)^{-1}(D+a)^{-1}=\frac alG_lJ_a .
\end{equation}

\begin{lemma}\label{res1}
For $l>0$ and $w\in\R^d$: $|EG_lw|^2\le\frac l2|w|^2$ and $\HS{J_l}\le\tau$.
\end{lemma}

\begin{proof}
Let $v=G_lw$. Then $(D+l)v=lw$, so $Mv=(1+l)v-lw$, and by Lemma~\ref{ids}
\[
|Ev|^2=|v|^2-|Mv|^2=-(2l+l^2)|v|^2+2l(1+l)\ip vw-l^2|w|^2\le\Bigl(\frac{l^2(1+l)^2}{2l+l^2}-l^2\Bigr)|w|^2=\frac l{2+l}|w|^2 .
\]
$J_l=(D+l)^{-1}A\tp E$ vanishes on the kernel of $A$, so its rank is at most $\tau$, and it is a contraction.
\end{proof}

\begin{lemma}\label{decay}
If $B$ commutes with $M$, then $(t+1)\HS{EM^tB}\le\HS B$ and $(t+1)\HS{E'(M\tp)^tB\tp}\le\HS B$ for all $t\ge0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{ids}, $\HS{EM^iB}=\HS{M^iB}-\HS{M^{i+1}B}$, so the sum over $i\le t$ is at most $\HS B$. The terms are nonincreasing in $i$, as $EM^{i+1}B=(EM^iB)M$. The second claim is the same for $M\tp$ and $E'$.
\end{proof}

\begin{lemma}[number of fast directions]\label{fast}
For all integers $u\ge0$ and $0<l\le1$, $\;l\,\HS{M^uJ_l}\le Z\tau/(u+1)$ with $Z=23328$.
\end{lemma}

\begin{proof}
We use strong induction. For $u=0$ the claim follows from Lemma~\ref{res1}. Let $u'\ge1$, and let the claim hold for all smaller integers and all $0<l\le1$. Put $v=\lfloor u'/2\rfloor$, $u=\lfloor v/2\rfloor<u'$ and $t=v-u$. For $0<l\le1$ let $a=l/36$,
\[
V=M^{2v}J_l,\qquad W=VJ_a^2,\qquad X=E'(M^vJ_a)\tp,\qquad Y=EM^vJ_a .
\]
As $D=E'^{\mathsf T}LE$ and all functions of $M$ commute, $W=\frac1lG_l\,(M^vJ_a)\,D\,(M^vJ_a)=\frac1lG_lX\tp LY$, and $W$ is a contraction. By Lemma~\ref{decay} with $B=M^uJ_a$ and the induction hypothesis for $u$ and $a$,
\[
\HS X,\ \HS Y\ \le\ \frac{\HS{M^uJ_a}}{t+1}\ \le\ \frac{36\,Z\tau}{l(u+1)(t+1)} .
\]
Let $\rho=4/(u'+1)$. Since $(u+1)(t+1)\ge(v+1)^2/4$ (check $v=2u$ and $v=2u+1$) and $v+1\ge(u'+1)/2$, we have $1/((u+1)(t+1))\le\rho^2$. Lemma~\ref{key} with $z=648\rho/l$ gives
\[
l\,\HS W\le2\cdot648\,\rho\tau+\frac{36\,Z\rho^2\tau}{648\,\rho}=2592\,\rho\tau=\frac{10368\,\tau}{u'+1}=:C^2 .
\]
From $J_a+G_a=I$ we get $V=W+VJ_aG_a+VG_a$, and $VG_a=\frac1{36}G_lM^{2v}J_a$ by~\eqref{JG}. Let $\varphi(l)=\sqrt l\,\|M^{2v}J_l\|_2$. As $J_a$ and $G_l$ are contractions and $\sqrt l=6\sqrt a$,
\[
\varphi(l)\le C+2\cdot\frac1{36}\cdot6\,\varphi(l/36)=C+\tfrac13\varphi(l/36)\qquad(0<l\le1).
\]
By Lemma~\ref{res1}, $\varphi$ is bounded by $\sqrt\tau$. So its supremum over $0<l\le1$ is at most $\frac32C$, and $\varphi(l)^2\le\frac94C^2=Z\tau/(u'+1)$. Finally $\HS{M^{u'}J_l}\le\HS{M^{2v}J_l}$, as $2v\le u'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{up}]
Let $|w|=1$, $m_1=\lfloor m/2\rfloor$, $m_2=m-m_1$ and $0<l\le1$. By $I=G_l+J_l$, Lemma~\ref{res1}, Lemma~\ref{decay} with $B=M^{m_1}J_l$, and Lemma~\ref{fast},
\begin{align*}
|EM^mw|^2&\le2|EG_lM^mw|^2+2|EM^{m_2}(M^{m_1}J_l)w|^2\\
&\le l+\frac{2\HS{M^{m_1}J_l}}{m_2+1}\le l+\frac{2Z\tau}{l(m_1+1)(m_2+1)}\le l+\frac{8Z\tau}{l(m+1)^2},
\end{align*}
since $(m_1+1)(m_2+1)\ge(m+1)^2/4$. Let $l=432\sqrt\tau/(m+1)$, and note $432^2=8Z$. If $l\le1$, this gives $\Delta_m\le864\sqrt\tau/(m+1)$. If $l>1$, this holds because $\Delta_m\le1$. Lemma~\ref{known} gives $F\le432(T-1)\sqrt\tau/(m+1)$. For one data point per task $\tau=T$.
\end{proof}

\section{Proof of Theorem~\ref{low}}

\paragraph{Conventions.} We build tasks in $\Cx^n=\R^{2n}$ with the real inner product $\mathrm{Re}\ip\cdot\cdot$, where $\ip\cdot\cdot$ is conjugate linear in the first argument. The projection orthogonal to $b$ complex orthonormal vectors $x_i$ (the \emph{normals}) is the product of two commuting real tasks of rank $b$, with normals $(x_i)_i$ and $(\mathrm ix_i)_i$. The squared errors of these two tasks at a state $y$ add up to $\sum_i|\ip{x_i}y|^2$. We use two remarks. For fixed tasks the supremum of $F$ over the starts with $|w_0|\le1$ is nonincreasing in $m$, since $Mw_0$ is again such a start. So tasks for some $m'\ge m$ also serve for $m$. Extra directions in all row spaces, or in all solution spaces, change nothing for starts in the original space.

\paragraph{Slow rotations.} Let $N\ge1$ and $m\ge N$. Let the index $k$ run through the $N$ integers from $-\lfloor(N-1)/2\rfloor$ to $\lfloor N/2\rfloor$, and let $\theta_k=2\pi k/m$, so $|\theta_k|\le\pi N/m\le\pi$. The space is the orthogonal sum of $N$ blocks $\Cx^2$, one for each $k$. Let $n\ge3$ and $\gamma=2\pi/n$. For $x\in[0,1/2]$ and $s=\pm1$ consider the unit vectors
\[
u_j=\bigl(\sqrt{1-x},\ \sqrt x\,e^{\mathrm isj\gamma}\bigr),\qquad\ip{u_j}{u_{j-1}}=1-x+x\,e^{-\mathrm is\gamma},\qquad u_n=u_0 .
\]
The inner product runs along the chord from $1$ to the midpoint of $1$ and $e^{-\mathrm is\gamma}$. Its phase has absolute value $\psi\in[0,\pi/n]$, every such value occurs, and its modulus is $\cos(\pi/n)/\cos(\pi/n-\psi)$. Take $\psi=|\theta_k|/n$ and the suitable sign $s$. Then projecting $u_0$ in turn on the lines of $u_1,\dots,u_n$ multiplies it by $\rho_ke^{\mathrm i\theta_k}$, with
\[
\ln\rho_k=-\int_0^{|\theta_k|}\tan\frac{\pi-t}n\,dt\ge-|\theta_k|\tan\frac\pi n .
\]
Let $h_k$ be the vector $u_0$ in block $k$, let $h_k'$ be a unit vector orthogonal to $h_k$ in this block, let $V$ be the span of all $h_k$, and $\rho=\min_k\rho_k$. After the loop, project on the line of $\cos(\beta_k)h_k+\sin(\beta_k)h_k'$ with $\cos^2\beta_k=\rho/\rho_k$, and then on the line of $h_k$. In all blocks together the result on $V$ is $\rho U$, where $Uh_k=e^{\mathrm i\theta_k}h_k$, and
\begin{equation}\label{rho}
\rho^{2m}\ge\exp\bigl(-2\pi N\tan(\pi/n)\bigr).
\end{equation}

\paragraph{Excursion.} Let $g=N^{-1/2}\sum_kh_k$ and $f=h_0'$. Let $\ell\ge2$ be even, $\delta>0$ and $a_j=\delta\min(j,\ell-j)$. After the rotations come the tasks with normals $w_j=\cos(a_j)f-\sin(a_j)g$ for $j=1,\dots,\ell$. After task $j$ the state lies in the span of $V\ominus g$ and $v_j=\cos(a_j)g+\sin(a_j)f$, where $V\ominus g$ is the orthogonal complement of $g$ in $V$. Since $v_0=v_\ell=g$ and $\ip{v_j}{v_{j-1}}=\cos\delta$, the product of these projections is on $V$
\[
K=I-(1-\kappa)gg^*,\qquad\kappa=\cos^\ell\delta\ge1-\ell\delta^2/2 .
\]
For $y\in V$ the errors are $|\ip{w_j}y|^2=\sin^2(a_j)|\ip gy|^2$. Further, $\sum_ja_j^2=\delta^2(\ell^3/12+\ell/6)\ge\delta^2\ell^3/12$. One cycle is $M=\rho KU$ on $V$.

\begin{lemma}\label{surv}
$|(M^*)^mg|^2\ge\rho^{2m}\Bigl(1-\dfrac{16m}N\cdot\dfrac{1-\kappa}{1+\kappa}\Bigr)$.
\end{lemma}

\begin{proof}
Let $y_t=(U^*K)^tg$, $b_t=\ip g{y_t}$ and $\alpha_t=\ip g{(U^*)^tg}=\frac1N\sum_ke^{-\mathrm i\theta_kt}$. From $|Ky|^2=|y|^2-(1-\kappa^2)|\ip gy|^2$ we get $|y_m|^2=1-(1-\kappa^2)\sum_{t<m}|b_t|^2$. From $y_t=U^*y_{t-1}-(1-\kappa)b_{t-1}U^*g$ we get $b_t=\alpha_t-(1-\kappa)\sum_{s<t}\alpha_{t-s}b_s$. So the generating functions $\mathcal A(\zeta)=\sum\alpha_t\zeta^t$ and $\mathcal B(\zeta)=\sum b_t\zeta^t$ satisfy
\[
\mathcal B=\frac{\mathcal A}{\kappa+(1-\kappa)\mathcal A}\qquad(|\zeta|<1).
\]
$\mathcal A$ is a mean of terms $1/(1-\zeta e^{-\mathrm i\theta_k})$, which have real part above $1/2$. So $|\mathcal B|\le2|\mathcal A|/(1+\kappa)$. The $\theta_k$ are distinct multiples of $2\pi/m$, so $\alpha_t$ has period $m$ and $\sum_{t<m}|\alpha_t|^2=m/N$. With Parseval's identity on $|\zeta|=p$, where $p^{2m}=1/2$,
\[
\frac12\sum_{t<m}|b_t|^2\le\sum_{t\ge0}|b_t|^2p^{2t}\le\frac4{(1+\kappa)^2}\sum_{t\ge0}|\alpha_t|^2p^{2t}\le\frac4{(1+\kappa)^2}\cdot\frac{m/N}{1-1/2} .
\]
So $\sum_{t<m}|b_t|^2\le16m/(N(1+\kappa)^2)$. As $(M^*)^mg=\rho^my_m$, the claim follows.
\end{proof}

\paragraph{The forgetting.} Let $m\ge N\ell$, $\delta^2=N/(8m\ell)$, and let $w_0$ be the normalized vector $(M^*)^mg$. Then $1-\kappa\le N/(16m)\le1/16$, and the bracket in Lemma~\ref{surv} is at least $1-16/31=15/31$. So $|\ip g{M^mw_0}|^2=|(M^*)^mg|^2\ge\frac{15}{31}\rho^{2m}$. Further, $a_j^2\le\delta^2\ell^2/4=N\ell/(32m)\le1/32$, so $\sin^2a_j\ge\frac{95}{96}a_j^2$. Counting only the errors of the excursion tasks,
\begin{equation}\label{TF}
TF\ge\frac{15}{31}\,\rho^{2m}\cdot\frac{95}{96}\cdot\frac{\delta^2\ell^3}{12}=\frac{15}{31}\cdot\frac{95}{96}\cdot\frac{N\ell^2}{96\,m}\,\rho^{2m}\ge\frac{N\ell^2}{201\,m}\,\rho^{2m} .
\end{equation}

\paragraph{Tasks of rank $b$, and their number.} The loops of $b$ different blocks run in the same tasks. Let $b=\min(r,N)$ and split the blocks into $\lceil N/b\rceil\le2N/b$ batches of $b$ blocks. The last batch is filled up with idle blocks, for which the normal is always $h_k'$; this does not act on the state. Each batch takes $n+2$ complex tasks: first those with the normals orthogonal to $u_j$ in each block of the batch, for $j=1,\dots,n$, then the one with $\cos(\beta_k)h_k'-\sin(\beta_k)h_k$, then the one with $h_k'$. The excursion tasks get $b-1$ further normals $h_k'$ with $k\ne0$, which are orthogonal to the state. Together these are $2(\lceil N/b\rceil(n+2)+\ell)$ real tasks of rank $b$ in $\R^{4N}$, with solution spaces of dimension $4N-b$. Take $n=20N$ and $\ell=2\lfloor T/8\rfloor$. Then $2\ell\le T/2$, and
\[
2\Bigl\lceil\frac Nb\Bigr\rceil(n+2)\le\frac{88N^2}b\le\frac T2\qquad\text{if}\qquad N\le\min\Bigl(\frac T{176},\sqrt{\frac{rT}{176}}\Bigr).
\]
Repeat the last task to reach the number $T$. This does not change the state after a cycle.

\begin{proof}[Proof of Theorem~\ref{low}]
\emph{Case $Q\ge352$.} Let $N=\lfloor Q/176\rfloor$, so $N\ge2$ and $N\ge Q/352$. The conditions on $N$ hold, and $4N-b\le q$. Pad the rows by $r-b$ and the solution spaces by $q-(4N-b)$ directions. We have $T\ge Q\ge352$, so $\ell\ge(T-7)/4\ge0.245\,T$. By~\eqref{rho}, $\rho^{2m}\ge\exp(-2\pi N\tan\frac\pi{20N})\ge\exp(-2\pi\tan\frac\pi{20})\ge0.3695$. For $m\ge N\ell$, \eqref{TF} gives
\[
F\ge\frac{0.3695\cdot0.245^2\,NT}{201\,m}\ge\frac{NT}{9100\,m}\ge\frac{QT}{3.3\cdot10^6\,m} .
\]
For $m<N\ell$ use the tasks for $m'=N\ell$. Then $F\ge T/(9100\,\ell)\ge4/9100>1/2300$.

\emph{Case $Q<352$.} Take tasks in the real plane with rank $1$, padded to rank $r$ and to solution spaces of dimension $q$. Their solution spaces are the lines at the angles $a_j=\delta\min(j,\ell-j)$ for $j=1,\dots,\ell$, with $\ell=2\lfloor T/2\rfloor\ge2T/3$ and $\delta^2=1/(\ell m)$. If $T$ is odd, the last one is repeated. Let $w_0$ be a unit vector on the line at angle $0$. For $m\ge\ell$ we have $a_j\le1/2$, so $\sin^2a_j\ge\frac{11}{12}a_j^2$, and $|M^mw_0|^2=\cos^{2\ell m}\delta\ge(1-\frac1{\ell m})^{\ell m}\ge\frac14$. So
\[
TF\ge\frac14\cdot\frac{11}{12}\cdot\frac{\delta^2\ell^3}{12}=\frac{11\,\ell^2}{576\,m},\qquad F\ge\frac T{118\,m}\ge\frac{QT}{41600\,m} .
\]
For $m<\ell$ use the tasks for $m'=\ell$. Then $F\ge\frac{11}{576}\cdot\frac\ell T\ge\frac1{80}$.
\end{proof}

\section{Proofs of the corollaries and of Theorem~\ref{cd}}\label{sec:cd}

\begin{proof}[Proof of Corollaries~\ref{one}, \ref{rk} and~\ref{res}]
The lower bounds are Theorem~\ref{low}, with $r=1$ and $q=d-1$ for Corollary~\ref{one}. For the upper bounds, $F\le1$ always, $F\le(T-1)q/(2m)$ by Lemma~\ref{known}, and $F\le432(T-1)\sqrt{rT}/(m+1)$ by Theorem~\ref{up}. For $r<T$ these three suffice, and this covers Corollary~\ref{one}. For $r\ge T$ and $T\ge3$ use also $F=O(T^2/m)$ from~\cite{S}. For $T=2$, let $x$ run through the squared cosines of the principal angles between the two solution spaces. Then $F\le\frac12\max_xx^{2m-1}(1-x)\le1/(4m)$. Corollary~\ref{res} is Corollary~\ref{one} for the supremum over all dimensions, multiplied by $T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cd}]
The map $y_j\mapsto\sqrt{l_j}\,y_j$ and a shift reduce the claim to $l_j=1$, $y^*=0$ and $f(y)=\frac12y\tp Hy$. Write $H=AA\tp$. The rows $x_j$ of $A$ are unit vectors, and every choice of $n$ unit vectors occurs. The exact step in coordinate $j$ is $y_j\mapsto y_j-(Hy)_j$. For $w=A\tp y$ it reads $w\mapsto w-x_j\ip{x_j}w=P_jw$. So $A\tp y^k=M^kA\tp y^0$ with $M=P_n\cdots P_1$, and $2f(y^k)=|M^kA\tp y^0|^2$. Therefore
\[
\sup_{|y^0|=1}2f(y^k)=\|M^kA\tp\|^2=\|A(M\tp)^k\|^2=\sup_{|w|=1}|A(M\tp)^kw|^2
\]
with the operator norm $\|\cdot\|$. Here $M\tp=P_1\cdots P_n$ is the cycle in the reversed order, so the right side is the supremum of $nF$ over the starts, for the reversed order after $k$ cycles. Theorem~\ref{up} gives $2f(y^k)\le432\,(n-1)\,n^{3/2}/(k+1)$, which is at most $432\,n^{5/2}/k$. The order of the supremum follows from Corollary~\ref{res}.
\end{proof}

A script in~\cite{REPO} builds the tasks of Theorem~\ref{low} for small $N$ and evaluates the identities of Lemma~\ref{ids} on several families of tasks.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}